\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\mathrm d}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\DeclareMathOperator{\conv}{conv}
\title{\textbf{Fixed-frequency non-identifiability and a sharp known-scale threshold for curvature discrimination from separated Dirac detector records}}
\author{Lin Tao\\{\small Independent Researcher, Shanghai, China}\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Can finitely many calibrated detector gaps distinguish weak de Sitter curvature from Minkowski vacuum when the same real switching shape is reused at every gap but only finitely many polynomial moments of each switch are known? We study the exact separated complex off-diagonal scalar-density records of a free massless four-component Dirac field on one comoving geodesic, with the conformal vacuum and trusted proper clocks. For every fixed finite menu of distinct positive gaps, optionally including zero, every finite family of positively separated compact windows and every smooth-feasible finite polynomial moment calibration, we construct fixed smooth positive nominal switches and an exact flat alias at all sufficiently small curvature parameters $H>0$. The flat switches preserve support, positivity and calibrated moments and differ from the nominal switches by $O(H^2)$ in every fixed $C^\ell$ norm. The curvature radius in this result can depend on the fixed menu. In contrast, when the positive curvature scale $H$ of the curved hypothesis is known and the predetermined design may depend on it within a fixed bounded gap interval, the exact minimum is four distinct nonnegative settings. A sixth centered finite-difference contrast at $0,h,2h,3h$, with $h$ proportional to $H$, separates the full admissible observation images with a raw gap bounded below by a positive constant times $H^8$. For every bounded menu of at most three settings, including arbitrarily rapid coalescence, an exact positive moment-matched flat alias instead exists uniformly for small $H$. The converse uses separate even and normalized odd squared-gap divided differences, joint confluent exponential-rational rank, positive moment-preserving smoothing and a finite cover of real nonlinear inversions. These results concern exact finite integrated records, not adaptive or continuum designs, additional observables, optimized noise rates or finite-shot outcome laws.
\end{abstract}

\section{Question and physical context}

Particle detectors coupled to the scalar density of a Dirac field provide a response distinct from a direct probe of the spinor two-point function. In Minkowski vacuum the massless scalar-density contraction is proportional to a massless scalar correlator in twice the spacetime dimension \cite{LoukoToussaint2016}. A corresponding dimension-doubling relation in de Sitter spacetime is established in \cite{AhmedFarukRahman2023}. These are forward response results. We study the inverse question when the temporal controls are not fully calibrated.

For comparison, the motivating conformal-transport calculation can be given entirely here. Write an $n$-dimensional conformally flat metric as $g=\Omega^2\eta_{\rm flat}$ with smooth positive time-dependent $\Omega=\Omega(\eta)$, and take comoving windows, transported conformal vacuum and scalar-density prescription. Each proper-time element obeys $\dd\tau=\Omega\,\dd\eta$ and the massless Dirac field has Weyl weight $-(n-1)/2$. The separated scalar-density correlator thus gains $\Omega(\eta)^{-(n-1)}\Omega(\eta')^{-(n-1)}$. Substituting both proper-time elements into the pair record gives the flat kernel with complex effective window
\[
  w_a(\eta)=\chi_a(\tau_a(\eta))\Omega(\eta)^{2-n}
          \exp[-i\omega\tau_a(\eta)],
\]
and the conjugate window at the second endpoint. In particular at zero gap it is a real smooth compactly supported window (the Weyl prefactor is one in $n=2$ and $\Omega^{-2}$ in $n=4$). The separated pair records agree exactly under this window transformation. More general conclusions about records require conformal transport of all of the measurement operations, not just these two-point factors. In this paper we use only the separated two-point transport identity. At nonzero gap, $\exp[-i\omega\tau_a(\eta)]=\exp[-i\int^\eta\omega\Omega(u)\,\dd u]$ up to an overall phase: its instantaneous conformal-time frequency is $\omega\Omega$. A real effective amplitude cannot in general transform this pointwise phase into a common fixed-gap phase. This is a failure of the elementary transport prescription, not injectivity of the integrated finite observation map, as the exact aliases below demonstrate. Moreover zero-gap transport changes the time support and may change the normalization and prescribed proper-time moments. Neither prescription is used as the inverse construction here. No massive-field, nonconformal detector, microscopic instrument, or curvature-source energy conclusion is imported from this motivating calculation.

Our comparator is inertial Minkowski vacuum, not a thermal Minkowski field. We use exactly the same physical proper-time intervals, phases, frequencies and kernel normalization in both models. Each window has its own unknown but moment-calibrated nonnegative switch. Crucially, the profile in a given window must be the same for all recorded gaps. The stronger finite-menu condition cannot be handled by fitting a separate switching function for each frequency. We show that even the shared-switch problem has an exact alias for any fixed finite menu.

Our first contribution is an existence theorem within the specified fibres of switching shapes for every fixed finite menu. It does not assert that all nominal shapes yield aliases or that the construction works with an arbitrary fixed bound on derivatives. Its curvature radius may depend on the menu and the priors. We then distinguish the known-scale design problem: if the same predetermined menu in both worlds is allowed to depend on the known positive $H$ of the curved hypothesis and its gaps remain in a fixed bounded interval, four settings are necessary and sufficient. The obstruction for at most three settings is uniform over arbitrarily fast coalescence. Both results use finite-dimensional local inversion; the four-setting contrast is a separate range-separation argument. None is a rate-optimal noise or experimental tolerance theorem.

\section{Separated proper-clock scalar-density record}
\label{sec:model}

Use units $c=\hbar=1$ and signature $+---$. Consider the expanding de Sitter metric and one fixed comoving spatial point:
\begin{equation}
 \dd s^2=\dd t^2-a(t)^2\dd\mathbf{x}^2,\qquad
 a(t)=e^{Ht},\qquad \eta_H(t)=\frac{1-e^{-Ht}}{H}.
\end{equation}
Here $t$ is proper time on the geodesic, $\dd\eta_H/\dd t=a(t)^{-1}$ and the time origin is arbitrary. Let $O=:\bar\psi\psi:$ denote the Wick scalar density with the conformal-vacuum prescription. The field is a free massless four-component Dirac field; the conformally transported spinor in a conformal tetrad has weight $a^{-3/2}$. The separated density two-point function transforms by $a(t)^{-3}a(s)^{-3}$, because each endpoint contains two spinors and the spin-frame factors cancel in the scalar. Vacuum normal ordering removes the disconnected term. We do not vary the composite-field prescription between worlds.

The flat density contraction at separated points, in the conventions of \cite[Eqs.~(3.19)--(3.24)]{LoukoToussaint2016}, is
\begin{equation}
 W_M(x,y)=\frac{N_4\Gamma(2)^2}{4\pi^4}
 \bigl[|\mathbf{x}-\mathbf{y}|^2-(t-s-i0)^2\bigr]^{-3},
 \qquad N_4=4 .
\end{equation}
On the same inertial spatial point, for $d=t-s\ne0$, this is $A/d^6$ with
\begin{equation}
 A=-\pi^{-4}.
\end{equation}
The sign arises from the inverse cube of the negative timelike invariant. Equivalently, the scalar Wightman function in eight dimensions has coefficient $\Gamma(3)/(4\pi^4)=1/(2\pi^4)$ multiplying that inverse cube, and the dimension-doubling factor for a four-component Dirac density is $N_4\Gamma(2)^2/\Gamma(3)=2$. Negative separated timelike values do not contradict positive type of the underlying distribution.

Directly,
\begin{equation}
 \eta_H(t)-\eta_H(s)=e^{-H(t+s)/2}\frac{2}{H}\sinh(Hd/2).
\end{equation}
The midpoint exponential cancels exactly against the two density weights. Consequently the physical proper-clock kernels on separated time rectangles are
\begin{equation}
 \boxed{\quad W_H(t,s)=A\left[\frac{H}{2\sinh(H(t-s)/2)}\right]^6,
 \qquad W_0(t,s)=\frac{A}{(t-s)^6}.\quad}
 \label{eq:kernel}
\end{equation}
The conformal-geodesic result agrees with the dimension-doubled de Sitter correlator in \cite[Sec.~2.2; arXiv v2 Eqs.~(101)--(106)]{AhmedFarukRahman2023}. No extra integration Jacobian belongs to \eqref{eq:kernel}, since our integrations remain in proper time, and no long-time rate approximation is used.

Take $K\ge2$ nondegenerate compact intervals $I_i=[a_i,b_i]$ of strictly positive pairwise separation, relabelled in increasing time order. For real switches $v_i$ and a fixed real gap $\omega$ define, for $i\ne j$,
\begin{equation}
 C^H_{ij}[v;\omega]=
 \int_{I_i}\int_{I_j}v_i(t)v_j(s)
 e^{-i\omega(t-s)}W_H(t,s)\,\dd s\,\dd t.
 \label{eq:record}
\end{equation}
These are the finite phase-weighted, separated cross-window correlations under consideration. There is no coincident distribution or diagonal subtraction in this map. Since the separated kernel is real and even in $d$,
\begin{equation}
 C^H_{ji}[v;\omega]=\overline{C^H_{ij}[v;\omega]},\qquad
 C^H_{ij}[v;-\omega]=\overline{C^H_{ij}[v;\omega]}.
 \label{eq:symmetry}
\end{equation}
At zero the record is real. Fix distinct positive $\omega_1,\dots,\omega_m$, and let $e\in\{0,1\}$ indicate inclusion of zero. We take $L=2m+e\ge1$. The real record dimension is
\begin{equation}
 N=L\binom{K}{2}.
 \label{eq:dimension}
\end{equation}
Only $i<j$ is needed in an independent record. No further redundancy or extra physical diagonal data is assumed.

The separated union of rectangles has $0<\delta\le |d|\le D<\infty$. With $x=Hd/2$,
\begin{align}
 -6\log(\sinh x/x)&=-x^2+\frac{x^4}{30}
                 -\frac{2x^6}{945}+O(x^8),\\
 (x/\sinh x)^6&=1-x^2+\frac{8x^4}{15}+O(x^6).
\end{align}
In particular the exact kernel has uniform expansion
\begin{equation}
 W_H=W_0\left(1-\frac{H^2d^2}{4}
                   +\frac{H^4d^4}{30}+O(H^6d^6)\right).
 \label{eq:expansion}
\end{equation}
The leading difference in the pointwise kernel is $-AH^2/(4d^4)$; an integrated complex coefficient at a given positive frequency need not be nonzero. The ratio is even in $H$ and analytic in $\zeta=H^2$ for $|\zeta|<4\pi^2/D^2$, uniformly on closed smaller disks and all separated rectangles, since the first nonzero zeros of $\sinh x/x$ occur at $x=\pm i\pi$. Thus the finite target is analytic in $\zeta$ and shifts by $O(H^2)$, of curvature order (with scalar-curvature convention $R=12H^2$). The linear-in-$H$ coordinate chirp is not itself a linear-in-$H$ proper-time record difference.

\section{Exact alias theorem}

For each window fix a finite nonnegative integer $r_i$ and real numbers $m_{ik}$, $0\le k\le r_i$, with $m_{i0}=1$. Assume these are feasible by a real nonnegative $C^\infty$ function supported in $I_i$. Define the calibrated fibre
\begin{equation}
 {\cal P}_i=\left\{
 v\in C_c^\infty(\R,\R):\ \supp v\subset I_i,\ v\ge0,\ 
 \int t^kv(t)\,\dd t=m_{ik}\ (0\le k\le r_i)
 \right\}.
 \label{eq:fibre}
\end{equation}
Any finite collection of polynomial constraints, with normalization, reduces to this stronger full-degree calibration by choosing missing moments from a feasible profile. The feasibility assumption excludes e.g.\ normalized point masses of zero variance. The chosen nominal profiles are not required to be the original feasible profiles.

\begin{theorem}[All finite calibrated frequency menus]
\label{thm:main}
For every fixed window family, every fixed finite frequency menu as specified in Sec.~\ref{sec:model}, and every smooth-feasible collection \eqref{eq:fibre}, there are fixed $p_i\in{\cal P}_i$, strictly positive on $\operatorname{int} I_i$, and $H_*>0$ such that for $0\le H<H_*$ there exist $q_i(H)\in{\cal P}_i$, strictly positive on $\operatorname{int} I_i$, with
\begin{equation}
 C^0_{ij}[q(H);\omega]=C^H_{ij}[p;\omega]
 \quad\text{for every }i\ne j\text{ and every prescribed }\omega .
 \label{eq:main}
\end{equation}
The same $p_i$ and the same $q_i(H)$ are used at every frequency. Moreover,
\begin{equation}
 q_i(0)=p_i,\qquad
 \supp p_i=\supp q_i(H)=I_i,\qquad
 \|q_i(H)-p_i\|_{C^\ell(\R)}=O(H^2)
 \label{eq:cl}
\end{equation}
for every fixed nonnegative integer $\ell$. The family is real analytic in $H^2$ in a finite-dimensional smooth affine slice. The constants and $H_*$ may depend on the full fixed menu, windows, priors and the selected profiles.
\end{theorem}

For a single nonzero gap this recovers the fixed-gap alias. The theorem also handles a zero-only menu, using one rather than two real components. If there is no record ($K=1$ or $L=0$), matching it is vacuous. The proof below explains why arbitrarily many fixed frequencies require exponential separation before pole extraction.

\section{Joint rank modulo polynomial moments}
\label{sec:rank}

\begin{lemma}[Exponential-rational independence]
\label{lem:exp}
Let $\Lambda\subset\R$ be finite with distinct elements. If rational functions $R_\lambda$ with complex coefficients satisfy
\begin{equation}
 \sum_{\lambda\in\Lambda}e^{-i\lambda t}R_\lambda(t)=0
\end{equation}
on a nonempty real open interval avoiding all poles, then every $R_\lambda$ is identically zero.
\end{lemma}
\begin{proof}
Multiply by a common nonzero polynomial denominator $D_0$ to obtain the entire function $\sum_\lambda e^{-i\lambda z}P_\lambda(z)$ with polynomial $P_\lambda=D_0R_\lambda$. By the holomorphic identity theorem it vanishes on $\C$. If at least one polynomial is nonzero, choose the largest $\lambda_*$ among nonzero terms and set $z=iy$ with $y\to+\infty$. Division by the largest exponential gives
\begin{equation}
 P_{\lambda_*}(iy)=-\sum_{\lambda<\lambda_*}
       e^{-(\lambda_*-\lambda)y}P_\lambda(iy).
\end{equation}
The right-hand side tends to zero because each of the finitely many strict positive differences dominates polynomial growth. A nonzero polynomial on that ray has magnitude asymptotic to $|a_n|y^n$ for its leading coefficient $a_n\ne0$ and degree $n\ge0$, impossible. Hence all polynomials and all rational functions vanish.
\end{proof}

This holds regardless of rational relations among frequencies, frequency spacing or signs. The zero in the exponent set accommodates the polynomial moment term even when zero is not measured.

Take arbitrary finite positive atomic partner measures
\begin{equation}
 \mu_j=\sum_\alpha w_{j\alpha}\delta_{c_{j\alpha}},
 \quad w_{j\alpha}>0,\quad c_{j\alpha}\in\operatorname{int} I_j .
\end{equation}
Each is nonempty; coincident nodes in one measure are merged. Nodes in different windows cannot coincide. The compatibility of these measures with the exact moment priors is established in Sec.~\ref{sec:moments}.

Fix $i<K$ and a nonempty open interval $U_i$ compactly contained in $\operatorname{int} I_i$. The flat partner feature at gap $\lambda$ from a later window $j>i$ is the real-time restriction of
\begin{equation}
 f_{j,\lambda}(z)=e^{-i\lambda z}T_{j,\lambda}(z),\qquad
 T_{j,\lambda}(z)=A\sum_\alpha
         \frac{w_{j\alpha}e^{i\lambda c_{j\alpha}}}{(z-c_{j\alpha})^6}.
 \label{eq:feature}
\end{equation}

\begin{lemma}[Joint real feature rank]
\label{lem:rank}
On $U_i$ the $L(K-i)$ real partner features, consisting of
$\Rea f_{j,\omega_l}$, $\Ima f_{j,\omega_l}$ and, if requested, $f_{j,0}$, are real-linearly independent modulo polynomials of degree at most $r_i$.
\end{lemma}
\begin{proof}
For real $t$, $f_{j,-\omega}(t)=\overline{f_{j,\omega}(t)}$. Thus the meromorphic extensions of the real and imaginary features are respectively $(f_{j,\omega}+f_{j,-\omega})/2$ and $(f_{j,\omega}-f_{j,-\omega})/(2i)$. These are holomorphic away from the nodes; taking real or imaginary parts at complex $z$ instead would be invalid.

Suppose a linear combination with real coefficients $a_{jl},b_{jl}$ for positive-gap features and $a_{j0}$ for zero (set $a_{j0}=0$ if omitted) equals a polynomial $P(t)$ on $U_i$. Subtracting it yields an identity of the form in Lemma~\ref{lem:exp} with frequency set $\{0,\pm\omega_l:1\le l\le m\}$ and rational coefficients
\begin{align}
 R_{\omega_l}&=\tfrac12\sum_{j>i}(a_{jl}-ib_{jl})T_{j,\omega_l},\\
 R_{-\omega_l}&=\tfrac12\sum_{j>i}(a_{jl}+ib_{jl})T_{j,-\omega_l},\\
 R_0&=\sum_{j>i}a_{j0}T_{j,0}-P.
 \label{eq:coeff}
\end{align}
All these rational coefficients vanish identically. At a node $c_{j\alpha}$ the coefficient of $(z-c_{j\alpha})^{-6}$ in $R_{\omega_l}$ is
\begin{equation}
 \tfrac12(a_{jl}-ib_{jl})A w_{j\alpha}e^{i\omega_l c_{j\alpha}} .
\end{equation}
There is no other pole at the same node, and every factor except the real-coefficient combination is nonzero. Thus $a_{jl}=b_{jl}=0$. Similarly $R_0$ has leading pole coefficient $a_{j0}A w_{j\alpha}$, since $P$ is regular there. This forces all zero-gap coefficients to vanish as well. Then $P=0$. The argument also applies if $m=0,e=1$.
\end{proof}

For one nonzero gap, a direct two-feature principal-part check suffices: with $z$ now measured from a pole, $\cos(\omega z)/z^6$ starts with $z^{-6}$ and $-\sin(\omega z)/z^6$ starts with $-\omega z^{-5}$. They separate the two real coefficients. For arbitrarily many gaps only inspecting the six Laurent orders of their combined sum at each pole is not enough. Lemma~\ref{lem:exp} first isolates entire frequency blocks, so no such finite-order limitation enters Lemma~\ref{lem:rank}.

Let
\begin{equation}
 X_i=\{h\in C_c^\infty(U_i,\R):\ \int t^kh(t)\,\dd t=0,\
                         0\le k\le r_i\}.
\end{equation}
The real linear map from $X_i$ to $\R^{L(K-i)}$ integrating $h$ against all partner features is onto. Indeed the moment map on all real test functions is onto $\R^{r_i+1}$, since an annihilator would be a nonzero polynomial vanishing as a distribution on an open interval. If the feature map restricted to $X_i$ were not onto, a nonzero real linear combination of its components would vanish on the moment kernel. Its functional on test functions would then factor through the moment map, so it equals integration against a polynomial of degree at most $r_i$. The distributional equality of smooth functions is pointwise equality on $U_i$, contradicting Lemma~\ref{lem:rank}. We may choose precisely $L(K-i)$ functions $h_{ia}\in X_i$ whose images are the standard coordinate basis. The directions are real and fixed, and are shared across all frequencies. The last window requires no directions.

\section{Positive smooth nominal profiles with exact moments}
\label{sec:moments}

\begin{lemma}[Interior designated atoms]
\label{lem:moments}
Each smooth-feasible fibre \eqref{eq:fibre} has a finite positive atomic representative of its prescribed moments with interior nodes, including at least $r_i+1$ designated distinct nodes of strictly positive mass.
\end{lemma}
\begin{proof}
Suppress $i$ and write $I=[a,b]$, $r=r_i$. For $r\ge1$, consider $v(t)=(t,\ldots,t^r)$ and the compact convex hull $Q=\conv v(I)$. It is full dimensional by affine Vandermonde rank at $r+1$ distinct points. The normalized feasible moment vector $m$ lies inside $Q$: otherwise a nontrivial supporting affine functional produces a nonnegative polynomial on $I$ of degree at most $r$ with zero integral against a smooth realizing density. That density is positive on a nonempty open subinterval. The polynomial must be zero there and hence identically zero, contrary to nontriviality.

Fix $r+1$ distinct interior nodes $c_l$. Allocate each a small positive mass $\epsilon$ with $(r+1)\epsilon<1$. The residual normalized vector
\begin{equation}
 m'=\frac{m-\epsilon\sum_{l=1}^{r+1}v(c_l)}
                {1-(r+1)\epsilon}
\end{equation}
remains in $\operatorname{int}Q$ for sufficiently small $\epsilon$. The convex hull of $v((a,b))$ is dense in $Q$. It contains the interior of $Q$: choose a small simplex in $\operatorname{int}Q$ strictly enclosing $m'$, approximate each vertex by points in the convex hull of the interior curve, and use continuity of strictly positive barycentric coordinates. Thus $m'$ is an actual finite convex combination of interior curve points. Add the allocated atoms, discard zero weights and merge duplicates; all designated nodes retain positive masses. For $r=0$ choose one unit atom in the interior.
\end{proof}

Apply Lemma~\ref{lem:moments} to all windows. At these atomic measures select the real directions $h_{ia}$ from Sec.~\ref{sec:rank}, keeping them fixed henceforth. The atoms are auxiliary, not physical switches. Replace the atoms of each window by narrow smooth nonnegative unit-mass bumps $b_{\alpha,\rho}$ supported in the interior near their corresponding nodes. Choose a fixed nonnegative normalized bump $g$ supported on $I$, positive throughout its interior and flat at the endpoints, for example a normalized multiple of $\exp[-1/((t-a)(b-t))]$ on $(a,b)$ and zero outside. Add a small floor mass $f>0$:
\begin{equation}
 p_{\rho,f}(t)=\sum_\alpha w_\alpha(\rho,f)b_{\alpha,\rho}(t)+fg(t).
\end{equation}
Keep the weights of non-designated atoms fixed. For the $r+1$ designated weights solve exactly the $r+1$ equations for the moments, including normalization. Their coefficient matrix, with entries $\int t^k b_{l,\rho}(t)\,\dd t$, tends to the Vandermonde $(c_l^k)$, which is invertible. The right-hand side, obtained after subtracting the non-designated and floor moments, tends to the vector supplied by the old designated weights. As $\rho,f\to0$ the solved weights converge to their original strictly positive values. Hence for sufficiently small nonzero $\rho,f$ all weights remain positive, every prescribed moment is exact, and the floor guarantees strict positivity on $\operatorname{int}I$.

The resulting smooth unit-mass measures converge weakly to the original atoms as $\rho,f\to0$. For each fixed direction $h_{ia}$ and real partner feature, the integrated kernel against $h_{ia}$ is a continuous function of the partner time on $I_j$, since the rectangles are separated. Weak convergence therefore transfers every entry of the real local response matrix to its atomic value. Denote the smoothed square matrices by $B_i$, indexed by later partners and all frequencies in the rows, and by $h_{ia}$ in the columns; their dimensions are $n_i=L(K-i)$. By construction $B_i\to\mathbf{1}_{n_i}$. For instance entrywise error below $1/(2n_i)$ implies $\|B_i-\mathbf{1}_{n_i}\|_\infty<1/2$ in the induced matrix norm, and thus invertibility. Finiteness allows all bump widths and floor masses to be chosen simultaneously small enough and nonzero so each $B_i$ is invertible. Freeze the resulting $p_i$ once and for all. Neither widths nor floor strengths will change with $H$. This is exact moment calibration and rank transfer, not a claim of full rank at every arbitrary smooth feasible profile.

\section{Shared-shape real derivative and nonlinear inversion}

There are exactly $N=\sum_{i<K} L(K-i)$ chosen directions. Let $u=(u_1,\ldots,u_{K-1})\in\R^N$ where $u_i$ has $n_i=L(K-i)$ coordinates. Define
\begin{equation}
 q_i(u)=p_i+\sum_{a=1}^{n_i}u_{ia}h_{ia}\quad(i<K),
 \qquad q_K(u)=p_K .
 \label{eq:slice}
\end{equation}
The moment equations hold exactly for every $u$, including normalization. The shape is assigned to each window, not to a pair or a frequency. Let $S_i$ be the union of direction supports in $U_i$. Since $S_i$ is compact in the interior of $I_i$, $b_i=\min_{S_i}p_i>0$. Set $M_i=\sum_a\|h_{ia}\|_\infty$. Then
\begin{equation}
 \|u\|_\infty<\min_{i<K}\frac{b_i}{2M_i}
 \label{eq:positive}
\end{equation}
implies $q_i(u)>b_i/2$ on $S_i$ and $q_i(u)=p_i$ elsewhere. The $M_i$ are positive because the images of the directions are nonzero. We obtain an ordinary open positivity neighbourhood in this finite-dimensional affine slice, not an interior of the infinite-dimensional nonnegative cone. Positivity need not be uniform at the interval endpoints; all switches are smooth there.

Define $F:\R^N\to\R^N$ to be the flat record of \eqref{eq:slice}, listing independent real components of \eqref{eq:record} with rows ordered by smaller endpoint $i$ and all later $j>i$, and all prescribed gap components. This is a polynomial of degree at most two in the real coordinates. At $u=0$ the complex derivative in pair $(i,j)$ and gap $\omega$ is
\begin{align}
 \delta C^0_{ij}={}&\int_{I_i}\int_{I_j}
 \big[\delta q_i(t)p_j(s)+p_i(t)\delta q_j(s)\big]\nonumber\\
 &\hspace{14mm}\times e^{-i\omega(t-s)}W_0(t,s)\,\dd s\,\dd t .
 \label{eq:deriv}
\end{align}
For each positive gap use both its real and imaginary parts; for zero use just the real part. Row block $i$ has columns only at $i$ and later indices $j$ (window $K$ is fixed). The diagonal block equals precisely the smoothed local matrix $B_i$. The second-endpoint terms in \eqref{eq:deriv} occupy the actual later columns; none is dropped. Thus the real derivative is square and block upper triangular:
\begin{equation}
 DF(0)=
 \begin{pmatrix}
 B_1 & * & \cdots & *\\
 0 & B_2 & \cdots & *\\
 \vdots & \ddots & \ddots & \vdots\\
 0&\cdots&0&B_{K-1}
 \end{pmatrix},\qquad
 \det DF(0)=\prod_{i<K}\det B_i\ne0 .
 \label{eq:triangular}
\end{equation}
In particular this is not a separate inversion of each pair or frequency with inconsistent profiles.

Let $Y(\zeta)$ be the corresponding real curved record at the fixed nominal $p$ using $\zeta=H^2$. The uniform analytic expansion \eqref{eq:expansion}, integrated against fixed $p$, gives real analyticity near zero and
\begin{equation}
 Y(\zeta)=F(0)+\zeta Y_2+O(\zeta^2),
\end{equation}
where the components of $Y_2$ are the relevant real and imaginary parts of
\begin{equation}
 -\frac14\int_{I_i}\int_{I_j}
 p_i(t)p_j(s)(t-s)^2 e^{-i\omega(t-s)}
 W_0(t,s)\,\dd s\,\dd t .
 \label{eq:y2}
\end{equation}
At zero only a real component is retained. The real components are integrals of fixed real cosine and minus-sine factors against the analytic series, avoiding any nonholomorphic operation on complex $\zeta$.

The finite-dimensional real analytic inverse function theorem applied at zero to \eqref{eq:triangular} yields a local inverse of $F$. Restrict its input chart in $u$ to the open positivity neighbourhood \eqref{eq:positive}; its image contains an open neighbourhood of $F(0)$. By continuity take $H_*>0$ sufficiently small that $Y(H^2)$ lies in the image chart for $0\le H<H_*$. Define
\begin{equation}
 u(H)=F^{-1}\big(Y(H^2)\big), \qquad
 q_i(H)=q_i\big(u(H)\big).
\end{equation}
This is exact nonlinear equality of the finite record $F(u(H))=Y(H^2)$, not merely cancellation at order $H^2$. The inverse is analytic in its real variables, and
\begin{equation}
 u(H)=H^2[DF(0)]^{-1}Y_2+O(H^4).
\end{equation}
Together with the fixed finite family of smooth directions this implies
\begin{equation}
 \|q_i(H)-p_i\|_{C^\ell}
 \le \|u(H)\|_\infty\sum_a\|h_{ia}\|_{C^\ell}
 =O(H^2)
\end{equation}
for each fixed $\ell$. The same family serves every $\ell$; constants may depend on $\ell$. All moments and exact supports remain physical. The symmetry \eqref{eq:symmetry} gives the negative gaps and reverse pairs. This proves Theorem~\ref{thm:main}.

For any finite set of strictly positive allowed difference tolerances in fixed $C^\ell$ norms, sufficiently small $H$ meets all tolerances. Independently imposed absolute hard norm caps, however, require slack at the selected nominal profiles to use this implication; arbitrary smooth moment feasibility does not ensure arbitrary absolute caps. We make no uniform statement about $H_*$ or numerical condition numbers.

\section{Sharp threshold for bounded known-scale frequency designs}
\label{sec:known-scale-threshold}

Theorem~\ref{thm:main} fixes the menu before choosing a sufficiently
small curvature radius. It does not resolve a different design problem:
suppose the positive curvature scale \(H\) of the curved hypothesis is
known, and the same menu, selected as a function of this scale, is used
in either world. Can finitely many settings then distinguish all
admissible curved and flat records? We retain the physical model
\eqref{eq:kernel}--\eqref{eq:record}, the separated intervals, the
switching fibres \eqref{eq:fibre}, and the shared shape at every gap.
For a fixed bound \(\Omega>0\) on the gaps, the exact threshold is
four settings. The observation map remains deterministic and exact.

\subsection{Statement and quantifiers}
Let \(0<\delta\le |t-s|\le D<\infty\) on all separated cross
rectangles, and write
\begin{equation}
 \begin{aligned}
 d&=t-s,\qquad
 R_H(d)=\left(\frac{Hd/2}{\sinh(Hd/2)}\right)^6,\qquad R_0(d)=1,\\
 W_H(d)&=\frac{A}{d^6}R_H(d),\qquad A=-\pi^{-4}.
 \end{aligned}
 \label{eq:kst-ratio}
\end{equation}
There is no change of clock, integration measure or gap calibration.
A menu is a set of distinct nonnegative gap magnitudes in
\([0,\Omega]\); repeated settings are redundant, and
\eqref{eq:symmetry} handles negative gaps and reverse pairs. For an
actual zero only one real component is observed. The intervals,
their number \(K\ge2\), the finite smooth-feasible polynomial
calibrations (including normalization), and \(\Omega\) are fixed.
The design is predetermined given the known scale and does not depend
on observed records.

\begin{theorem}[Four-setting threshold at known curvature scale]
\label{thm:known-scale-threshold}
For each such choice of frozen data there is an \(H_0>0\) with the
following properties for every \(0<H<H_0\).
\begin{enumerate}
\item Set \(c=\delta/(2D)\) and \(h=cH\). The four settings
\(\{0,h,2h,3h\}\subset[0,\Omega]\) make the flat and curved
observation images disjoint for all switches in the stipulated
fibres. One separated pair suffices: the real raw contrast
\begin{equation}
 Z_h=2\Rea C_{ij}(3h)-12\Rea C_{ij}(2h)
       +30\Rea C_{ij}(h)-20C_{ij}(0)
 \label{eq:kst-stencil}
\end{equation}
has a strictly positive gap between its flat and curved ranges,
\begin{equation}
 \inf_{\rm flat} Z_h-\sup_{\rm dS} Z_h
 \ \ge\ \frac{|A|c^6\delta^2}{16}H^8 .
 \label{eq:kst-raw}
\end{equation}
Here \(C_{ij}(\omega)\) denotes the record in the respective
world with its own admissible switches.
\item For every menu \(\mathcal M\subset[0,\Omega]\) of at most
three distinct settings, there are nominal switches
\(p_i^{\mathcal M}\in{\cal P}_i\) and flat switches
\(q_i^{\mathcal M,H}\in{\cal P}_i\), all strictly positive
on \(\operatorname{int} I_i\), with support exactly \(I_i\), such that
\begin{equation}
 C^0_{ij}[q^{\mathcal M,H};\omega]
 =C^H_{ij}[p^{\mathcal M};\omega]
 \quad (i\ne j,\ \omega\in\mathcal M).
 \label{eq:kst-alias}
\end{equation}
For each fixed nonnegative integer \(\ell\) there is a finite
\(B_\ell\), independent of \(\mathcal M,H\), for which
\begin{equation}
 \max_i\|q_i^{\mathcal M,H}-p_i^{\mathcal M}\|_{C^\ell(\R)}
 \le B_\ell H^2.
 \label{eq:kst-uniform}
\end{equation}
The nominal tuples can be chosen from a finite collection depending
only on the frozen data, with selection by menu alone.
\end{enumerate}
\end{theorem}

The uniform radius in part 2 is essential. A menu may approach zero
or undergo arbitrarily fast collisions as \(H\downarrow0\), and the
rule selecting it need not be continuous. The conclusion concerns
intersection of the two observation images at each menu and scale;
it does not assert an alias for every curved profile, or one nominal
tuple for all possible menus. The fixed-menu statement of
Theorem~\ref{thm:main} remains valid for arbitrary finite menu sizes.

\subsection{Four settings: a universal range separation}
The classical centered sixth finite-difference stencil
(cf.~\cite{Fornberg1988}) uses weights
\[
 (1,-6,15,-20,15,-6,1)\quad\text{on the indices }-3,\ldots,3 .
\]
Folding by cosine evenness yields \eqref{eq:kst-stencil}, since
\begin{equation}
 2\cos(3x)-12\cos(2x)+30\cos x-20
 =8(\cos x-1)^3=-64\sin^6(x/2).
 \label{eq:kst-fourier}
\end{equation}
For arbitrary admissible \(v_i,v_j\) in either world, the resulting
factor cancels the inverse-sixth singularity in the separated kernel.
Writing \(\operatorname{sinc} x=\sin(x)/x\) with the continuous value
at zero, the actual normalized contrast is
\begin{equation}
 T_h=\frac{Z_h}{-Ah^6}
 =\int_{I_i\times I_j}v_i(t)v_j(s)
          \operatorname{sinc}^6(hd/2)R_H(d)\,\dd t\,\dd s .
 \label{eq:kst-normalized}
\end{equation}
For flat records use \(R_0=1\).
The sign is important: \(-Ah^6>0\), so \(Z_h\) and \(T_h\) have
the same ordering. No weighted \(d^6\) moment is measured
separately. The nonnegative product density has total mass one.

For \(|x|\le1\), the elementary sine bound and Bernoulli's inequality
give \(1-x^2/6\le\operatorname{sinc}x\le1\) and consequently
\(1-x^2\le\operatorname{sinc}^6 x\le1\).
For \(|y|\le1\), \(\sinh(y)/y\ge1+y^2/6\), so
\[
 0<(y/\sinh y)^6\le (1+y^2)^{-1}\le1-y^2/2.
\]
Thus whenever \(HD/2\le1\) and \(hD/2\le1\), uniformly even when
the profiles in the two worlds vary independently,
\begin{equation}
 T_h^{\rm flat}\ge 1-h^2D^2/4,\qquad
 T_h^{\rm dS}\le 1-H^2\delta^2/8.
 \label{eq:kst-ranges}
\end{equation}
For the dimensionless design constant \(c=\delta/(2D)\le1/2\)
and \(h=cH\), the first lower bound is \(1-H^2\delta^2/16\).
The threshold \(1-3H^2\delta^2/32\) lies strictly between these
ranges. Multiplying by \(-Ah^6\) gives \eqref{eq:kst-raw}.
An upper-bound radius is
\(\min(2/D,\Omega/(3c))\), with \(H\) strictly below it.
This is a raw contrast lower bound of order \(H^8\),
not an optimal noise separation or finite-shot guarantee.
It follows from positivity, normalization and the separated
proper-time kernel, and requires no additional restrictions on
the calibrated moments.

\subsection{Compact menu domains and equivalent real coordinates}
\label{sec:kst-coordinates}
For the converse fix a menu type \((m,e)\), where \(e=0\) or \(1\)
indicates inclusion of an actual zero, \(m\) counts distinct positive
gaps and \(1\le m+e\le3\).
The empty menu is trivial. Sort the positive squared gaps
\(0<u_1<\cdots<u_m\le\Omega^2\) and compactify the parameter domain
to
\begin{equation}
 {\cal K}_{m,e}=\{(u_1,\ldots,u_m):
               0\le u_1\le\cdots\le u_m\le\Omega^2\}.
 \label{eq:kst-compact}
\end{equation}
For \(m=0,e=1\) this is a singleton. A point in the closure
may have repetitions or extra zeros, but it is only an auxiliary
parameter; it need not describe an actual menu of this type.

In place of raw sine and cosine, introduce the entire-in-\(u\)
functions
\begin{align}
 E(u,d)&=\cos(\sqrt u\,d)
       =\sum_{k=0}^{\infty}\frac{(-1)^k u^k d^{2k}}{(2k)!},\\
 O(u,d)&=-\frac{\sin(\sqrt u\,d)}{\sqrt u}
       =-\sum_{k=0}^{\infty}\frac{(-1)^k u^k d^{2k+1}}{(2k+1)!}.
 \label{eq:kst-evenodd}
\end{align}
The series define them at all complex \(u\), including
\(O(0,d)=-d\). At an actual positive gap \(\omega\), the integrals
of \(W_HE(\omega^2,d)\) and \(W_HO(\omega^2,d)\) give the real record
and the imaginary record divided by \(\omega\), respectively.
The latter division is invertible for positive \(\omega\).
For an actual zero there is only the even record.

The even list of nodes is \((u_1,\ldots,u_m)\) when \(e=0\)
and \((0,u_1,\ldots,u_m)\) when \(e=1\); the odd list is always
\((u_1,\ldots,u_m)\). For each list \((a_1,\ldots,a_l)\) replace
the evaluations of the corresponding feature by its successive
prefix divided differences
\[
 [a_1]f,\ [a_1,a_2]f,\ \ldots,\ [a_1,\ldots,a_l]f .
\]
An empty list contributes nothing. Make this transformation
separately for every pair. At an actual menu every list has
distinct nodes; the map is real triangular with nonzero
coefficient \(1/\prod_{j<k}(a_k-a_j)\) on \(f(a_k)\) in the
\(k\)-th output. Including the odd normalization, it is therefore
an invertible real linear map of the independent measurements,
of dimension \(L=2m+e\) per pair, identical in the two worlds.

The Hermite--Genocchi formula \cite{deBoor2005} supplies the
continuous extension to arbitrary confluent lists:
\begin{equation}
 [a_0,\ldots,a_k]f=
 \int_{\substack{\lambda_j\ge0\\\sum_{j=0}^k\lambda_j=1}}
     f^{(k)}\!\left(\sum_{j=0}^k\lambda_j a_j\right)
               \dd\lambda_1\cdots\dd\lambda_k .
 \label{eq:kst-hg}
\end{equation}
The simplex volume is \(1/k!\), with \(k=0\) meaning evaluation.
For completeness, on a monomial \(u^r\) the distinct-node
difference is zero for \(r<k\) and otherwise the complete
homogeneous polynomial of degree \(r-k\) in the nodes, by the
divided-difference recurrence. Expanding the derivative in the
simplex integral and using
\(\int\lambda^\beta=\prod_j\beta_j!/(|\beta|+k)!\)
gives precisely this polynomial. The uniformly convergent analytic
series and derivatives on the bounded rectangles extend the identity
to the two functions in \eqref{eq:kst-evenodd}, including coincident
nodes. Here \(k\le2\) on both lists. The transformed scalar factors
are therefore jointly continuous in the menu parameter
\(\mathbf a\in{\cal K}_{m,e}\) and \(d\) on the separated rectangles,
and uniformly bounded by a finite \(B\) depending on \(\Omega,D\).
Multiplication by \(W_H\), independent of \(u\), and integration
commute with these finite transformations and their confluent limits.

For a nonnegative normalized nominal tuple \(p\), denote the transformed
curved record at \(p\) by \(Y_{\mathbf a}(H)\) and its flat
counterpart by \(F_{\mathbf a}(0)\).
By \eqref{eq:expansion} the target displacement obeys
\begin{equation}
 \|Y_{\mathbf a}(H)-F_{\mathbf a}(0)\|_\infty
 \le B |A|\delta^{-6}\sup_{|d|\le D}|R_H(d)-1|
 \le B' H^2
 \label{eq:kst-target}
\end{equation}
for sufficiently small \(H\), with \(B'\) independent of the
nominal tuple and \(\mathbf a\). This bound is taken on the
transformed smooth kernel itself, not by applying an uncontrolled
raw-coordinate matrix to an arbitrary \(O(H^2)\) vector.

At a limit list the prefix differences are invertibly equivalent to
the normalized Hermite jets \(f^{(k)}(a)/k!\) at every distinct
node \(a\), for \(0\le k<\operatorname{mult}(a)\).
Indeed the polynomial of degree \(<l\) interpolating the full set of
jets is unique: homogeneous conditions force divisibility by
\(\prod_a(u-a)^{\operatorname{mult}(a)}\) of degree \(l\).
Existence follows from the resulting invertible square linear
system. In the monic Newton basis with the ordered repeated factors,
the coefficients are precisely the confluent prefix differences,
by the continuous distinct-node formula, or triangular Hermite
evaluation. Thus one may prove rank in the jet basis at each closure
point. This identification asserts no actual derivative measurements
at repeated gaps or at zero.

\subsection{Joint real rank at every compactified menu}
\label{sec:kst-rank}

\begin{lemma}[Confluent partner rank]
\label{lem:kst-rank}
Fix a type \(1\le m+e\le3\) and any point of \({\cal K}_{m,e}\).
For each later partner \(j>i\), choose any nonempty finite positive
atomic measure
\(\mu_j=\sum_\alpha w_{j\alpha}\delta_{c_{j\alpha}}\)
at distinct interior nodes of \(I_j\) with \(w_{j\alpha}>0\).
On a nonempty open interval \(U_i\) compactly contained in
\(\operatorname{int} I_i\), all \(L(K-i)\) transformed real flat
partner features are jointly independent modulo polynomials of
degree at most \(r_i\).
\end{lemma}

\begin{proof}
It suffices to use the Hermite jets described above with the flat
kernel \(A/(t-c_{j\alpha})^6\).
All the partner nodes are distinct globally (merge coincident
atoms within a window). Consider separately the jet multipliers
at zero and at nonzero cluster centers.

At a zero cluster, let \(z_E,z_O\) be the respective multiplicities
on the two lists, so \(z_E=z_O+e\).
Directly from \eqref{eq:kst-evenodd},
\begin{align}
 \partial_u^k E(0,d)&=\frac{(-1)^k k!}{(2k)!}d^{2k},\\
 \partial_u^k O(0,d)&=-\frac{(-1)^k k!}{(2k+1)!}d^{2k+1}.
 \label{eq:kst-zerojets}
\end{align}
The factorial normalization of jets is immaterial to independence.
The degrees occurring are distinct; the largest possible even
degree is four and the largest possible odd degree is five.
For three positive nodes all tending to zero the degrees are
\(0,\ldots,5\); for actual zero with two positive nodes tending
to zero they are \(0,\ldots,4\).
Partial zero clusters just restrict these sets. Upon division
by \(d^6\), every such monomial is a negative Laurent power.

At a nonzero cluster \(u_*=w^2>0\), the two lists have the same
multiplicity \(r\le3\). For complex \(d\) the entire extensions
are
\[
 E=\tfrac12(e^{-iwd}+e^{iwd}),\qquad
 O=\tfrac1{2iw}(e^{-iwd}-e^{iwd}).
\]
Using \(\partial_u=(2w)^{-1}\partial_w\), the negative-phase
multiplier of the \(k\)-th \(u\) derivative is a polynomial in
\(d\) of degree \(k\), with leading coefficients
\begin{equation}
 L^E_k=\tfrac12(-i/(2w))^k,\qquad
 L^O_k=\tfrac1{2iw}(-i/(2w))^k.
 \label{eq:kst-leading}
\end{equation}
This follows by induction: \(P\mapsto
(\partial_wP-idP)/(2w)\), starting from \(1/2\) or \(1/(2iw)\).
The corresponding positive-phase multiplier is the conjugate
on real \(d\). A real linear combination with coefficients
\(a_{jk},b_{jk}\) at one partner and this cluster gives a
negative-phase polynomial \(P_j(d)\) of degree at most \(r-1\).
At the highest degree with an active coefficient pair the
coefficient is proportional to
\[
 (-i/(2w))^k(a_{jk}+b_{jk}/(iw)).
\]
Here the coefficients are real, so this cannot vanish unless both
are zero. Descending in degree proves the real injectivity of
the map from the two sets of jets to this polynomial. Normalizing
each order by \(k!\) changes neither the degrees nor this argument.

We now show that no cancellations across clusters, partners or
the polynomial moment space are possible. Suppose a joint real
linear combination of all partner features equals a real polynomial
\(P(t)\) on \(U_i\).
Extend using the meromorphic time functions from the displayed
exponential formulas and the zero-cluster polynomials;
do not take a real or imaginary part of a complex-time function.
With \(z\) the complex time variable, the relation becomes
\begin{equation}
 \sum_{\lambda\in\{0,\pm w_1,\ldots,\pm w_b\}}
           e^{-i\lambda z}R_\lambda(z)=0,
 \label{eq:kst-exprat}
\end{equation}
where \(w_l\) are the distinct positive cluster frequencies,
each \(R_\lambda\) is rational and \(R_0\) includes \(-P\).
First separate the phases, as in Lemma~\ref{lem:exp}: clear the
node denominators to obtain an entire exponential-polynomial
identity, which extends by the identity theorem. If any polynomial
coefficient were nonzero, evaluate at \(z=iy\), divide by the
exponential for the largest frequency with a nonzero coefficient
and let \(y\to+\infty\). All lower-frequency terms decay
exponentially times polynomials, whereas the selected polynomial
cannot tend to zero on this ray. Thus every rational coefficient
vanishes identically.

Only after this phase separation take principal parts. At a node
\(c_{j\alpha}\) of a given partner, the coefficient for a negative
phase of frequency \(w\) has singular term
\[
 A w_{j\alpha}e^{iwc_{j\alpha}}
       \frac{P_j(z-c_{j\alpha})}{(z-c_{j\alpha})^6}.
\]
The contributions from every other node and partner are regular
at this point, and the prefactor is nonzero.
Since \(\deg P_j\le r-1\le2<6\), each numerator coefficient
belongs to a distinct strictly negative Laurent power. Vanishing
of the principal part implies \(P_j=0\); the real triangular
argument \eqref{eq:kst-leading} then gives all jet coefficients
for this partner and cluster equal to zero. At zero phase the
principal part at the same node is a nonzero scalar times a
linear combination of distinct powers
\((z-c_{j\alpha})^{p-6}\) with \(p\le5\) from
\eqref{eq:kst-zerojets}, all strictly negative. The moment polynomial
is regular there. Therefore all zero-cluster coefficients vanish
as well. This holds for each partner and cluster, leaving \(P=0\).
By the invertible Hermite-to-Newton change of basis the assertion
also holds in the continuous transformed coordinates.
\end{proof}

This proof covers all mixed, zero and nonzero clusters, including
the zero-only menu, irrespective of rational relations among
positive cluster frequencies. It is important to separate the
exponentials before extracting poles.
For a fourth even setting collapsing to zero the third even
derivative would have degree six; its flat feature after division
by \(d^6\) is a constant determined by normalization, so this
compactified rank argument stops exactly before that case.

\subsection{Positive calibrated profiles and the full derivative}
\label{sec:kst-physical-rank}

At an arbitrary closure point \(\mathbf a_*\) we transfer the
atomic rank to admissible smooth profiles.
If the stipulated polynomial calibration is not already complete
through some degree \(r_i\), choose any feasible smooth realizing
profile and complete its moments through the largest degree.
This only narrows the fibre, so matching the completed moments
also matches the original ones.

We recall explicitly why the moment construction in
Lemma~\ref{lem:moments} applies here. The moment curve
\(t\mapsto(t,\ldots,t^{r_i})\) on \(I_i\) has a full-dimensional
convex hull by affine Vandermonde rank. The normalized feasible
moment point is interior: a supporting affine hyperplane would
give a nonzero polynomial of degree at most \(r_i\), nonnegative
on \(I_i\), with integral zero against the nonnegative smooth
realizing switch. That switch is positive on a nonempty open
set, forcing the polynomial to vanish identically.
Reserve small positive masses at \(r_i+1\) distinct designated
interior nodes. After subtracting their moment contributions and
renormalizing, the residual point is still interior. The convex
hull of the interior moment curve contains every interior point
of the closed hull: approximate the vertices of a small strictly
enclosing simplex by convex combinations of interior curve points
and retain strict enclosure. The residual point is consequently
a finite convex combination of interior nodes. Adding the reserved
masses and merging duplicates gives a positive atomic representative
with the exact calibrated moments, including the designated nodes.
For \(r_i=0\) use a unit atom at a single interior node.
The atomic representatives may be fixed independently of the menu.

For each \(i<K\), choose a nonempty open interval \(U_i\) with
closure contained in \(\operatorname{int}I_i\), and define the
real test space
\[
 X_i=\left\{g\in C_c^\infty(U_i,\R):
   \int t^kg(t)\,\dd t=0,\quad 0\le k\le r_i\right\}.
\]
At the fixed compactified point \(\mathbf a_*\), the linear map
from \(X_i\) integrating \(g\) against the transformed features
of all later atomic partners is onto \(\R^{n_i}\), where
\(n_i=L(K-i)\).
The moment map on all real test functions is onto, since a
nonzero polynomial cannot annihilate every test function on
\(U_i\). A nonzero real annihilator of the restricted feature
map would factor through the moments and hence identify a joint
combination of features with a polynomial, first as distributions
and then pointwise, contradicting Lemma~\ref{lem:kst-rank}.
Select \(n_i\) fixed real directions \(h_{ia}\in X_i\) whose
atomic response vectors are the coordinate unit vectors.

For each window replace every atom by a narrow, interior,
nonnegative smooth unit-mass bump, and add a small positive
mass of a fixed normalized floor, smooth on \(\R\), supported
on \(I_i=[a_i,b_i]\) and strictly positive inside. For example
take the normalized multiple of
\(\exp[-1/((t-a_i)(b_i-t))]\) inside and zero outside.
Keep the nondesignated weights fixed and solve the \(r_i+1\)
exact moment equations for the designated bump weights.
Their square moment matrix tends to the invertible designated
Vandermonde as the bump widths shrink. As the widths and floor
mass tend to zero the solved weights converge to their original
strictly positive values. With small but nonzero widths and floor
mass every weight remains positive, all moments are exact, and
the resulting smooth \(p_i\) is strictly positive in the interior
with support exactly \(I_i\).

The corresponding measures converge weakly to the atomic
representatives. All selected feature kernels at
\(\mathbf a_*\), integrated against the fixed test directions,
are continuous in the partner time on the separated intervals.
Thus the smoothed local real matrices \(B_i\) tend to the
identity matrices of size \(n_i\).
Choose sufficiently small nonzero widths and floors simultaneously
in every window so \(\|B_i-\mathbf 1_{n_i}\|_\infty<1/2\) in
the induced matrix norm; each is then invertible.
Freeze these nominal profiles and directions for this chart.
The atoms and limiting profiles are auxiliary, not the physical
switches used in the alias.

With \(N=L\binom K2=\sum_{i<K}n_i\) real coordinates \(x\), set
\begin{equation}
 q_i(x)=p_i+\sum_{a=1}^{n_i}x_{ia}h_{ia}\quad (i<K),
 \qquad q_K(x)=p_K .
 \label{eq:kst-slice}
\end{equation}
All moments hold for every \(x\). The union of the direction
supports in a controlled window is compact in its interior, so
the minimum of \(p_i\) on it is positive. Choose a positive radius
\(\rho_{\rm pos}\) satisfying, for each \(i<K\),
\[
 \rho_{\rm pos}\sum_a\|h_{ia}\|_\infty
 \le \tfrac12\min_{\bigcup_a\operatorname{supp}h_{ia}}p_i .
\]
Then throughout the closed max-norm ball of this radius every
\(q_i(x)\) is strictly positive in the interior and unchanged
outside these supports. This is a positivity neighborhood of the
finite-dimensional slice, not an interior of the full nonnegative
cone in the function space.

For any \(\mathbf a\in{\cal K}_{m,e}\) let \(F_{\mathbf a}(x)\)
be the independent \(N\)-vector of flat transformed real records
at \(q(x)\), with rows ordered by the smaller endpoint \(i\)
and its later partners. This map is polynomial of degree at most
two in the real \(x\). For each transformed real kernel
\(K_{\mathbf a}(t,s)\) including \(W_0\), the actual derivative
at \(x=0\) is the integral of
\begin{equation}
 [\delta q_i(t)p_j(s)+p_i(t)\delta q_j(s)]K_{\mathbf a}(t,s)
 \label{eq:kst-derivative}
\end{equation}
on the pair's rectangle. Both endpoint terms are present, as in
\eqref{eq:deriv}. Order the column blocks by controlled window.
At \(\mathbf a_*\), the first term gives precisely \(B_i\) on
the diagonal block. The second term contributes only to later
column \(j\) when \(j<K\). There are no earlier columns in that
row block. Hence \(J_{\mathbf a_*}=D_xF_{\mathbf a_*}(0)\) is a
square real block upper triangular matrix, with determinant
\(\prod_{i<K}\det B_i\ne0\).
This is the full shared-switch derivative, including every pair
and every independent real coordinate of the menu.

\subsection{Uniform exact inversion and finite cover}
\label{sec:kst-uniform-inverse}

Keep the profiles and directions of the chart at \(\mathbf a_*\)
fixed. For all \(\mathbf a\) in the compact type domain write
\[
 F_{\mathbf a}(x)=F_{\mathbf a}(0)+J_{\mathbf a}x+
 Q_{\mathbf a}(x),\qquad J_{\mathbf a}=D_xF_{\mathbf a}(0),
\]
where \(Q_{\mathbf a}\) is homogeneous quadratic.
All coefficients are continuous on \({\cal K}_{m,e}\) by the
bounded confluent kernels of \eqref{eq:kst-hg}.
In some relative open neighborhood \(V\) of \(\mathbf a_*\),
a Neumann estimate gives
\[
 \|J_{\mathbf a}^{-1}\|_\infty\le M
       :=2\|J_{\mathbf a_*}^{-1}\|_\infty .
\]
Uniform coefficient bounds give a finite \(B_q\) such that
\[
 \|Q_{\mathbf a}(x)-Q_{\mathbf a}(y)\|_\infty
 \le B_q(\|x\|_\infty+\|y\|_\infty)\|x-y\|_\infty .
\]
The curved target \(Y_{\mathbf a}(H)\) is evaluated with the
fixed nominal tuple \(p\). Its displacement
\(\Delta_{\mathbf a}(H)=Y_{\mathbf a}(H)-F_{\mathbf a}(0)\)
obeys \eqref{eq:kst-target} uniformly on the whole type domain.

Choose \(0<\rho\le\rho_{\rm pos}\) with \(2MB_q\rho\le1/2\)
(the latter restriction is vacuous if \(B_q=0\)).
For \(H\) small enough that \(MB'H^2\le\rho/2\), uniformly for
\(\mathbf a\in V\), consider the map
\begin{equation}
 x\longmapsto J_{\mathbf a}^{-1}
           [\Delta_{\mathbf a}(H)-Q_{\mathbf a}(x)].
 \label{eq:kst-contraction}
\end{equation}
On the closed \(\rho\)-ball it has norm at most
\(\rho/2+MB_q\rho^2\le3\rho/4\)
and Lipschitz constant at most \(1/2\).
The contraction theorem yields an exact fixed point, hence
\[
 F_{\mathbf a}(x)=Y_{\mathbf a}(H),\qquad
 \|x\|_\infty\le2MB'H^2
\]
(the latter follows by comparison with the image of zero).
All its switches retain positivity, support and exact moments.
For each fixed \(\ell\), multiplication by the finite sum of the
direction \(C^\ell\) norms bounds the switching difference by
a chart-dependent constant times \(H^2\).

Every point of \({\cal K}_{m,e}\) admits such a chart and
relative neighborhood. Compactness gives a finite subcover.
The minimum of its finitely many positive curvature radii
is strictly positive, and the maximum of its finitely many
switching norm constants is finite for each fixed \(\ell\).
Taking a further finite minimum over types \(1\le m+e\le3\)
and the four-setting radius, and a finite maximum of the
corresponding norm constants, gives \(H_0\) and \(B_\ell\).
For the empty menu choose identical profiles.
Select a chart by menu alone, so a finite collection of nominal
tuples suffices; smoothness of the directions serves every fixed
\(\ell\). No regularity of the gap rule as a function of \(H\)
is needed.

At any actual menu the change of coordinates in
Sec.~\ref{sec:kst-coordinates} is invertible on the
independent original records, including the actual positive
odd frequency scaling. The exact nonlinear equality therefore
implies \eqref{eq:kst-alias}, and the symmetries give the reversed
pairs and negative gaps. The confluent Hermite data have never
been required as observations. This completes the proof of
Theorem~\ref{thm:known-scale-threshold}.

\subsection{Relation to the fixed-menu result and limitations}

The two results have distinct quantifier orders.
For a fixed finite menu, Theorem~\ref{thm:main} permits a
menu-dependent sufficiently small curvature radius, even if
four or many more frequencies are fixed.
For each sufficiently small known \(H\), the design
\(\{0,cH,2cH,3cH\}\) instead changes with \(H\); the fixed-menu
theorem does not imply that its radius for that particular
frozen menu reaches the scale used to choose it.
The converse here supplies a uniform radius only for bounded
menus with at most three settings. Its new ingredients are the
normalized even and odd squared-gap coordinates, joint
confluent rank and a compact finite cover of physical local
inversions, rather than an estimate on raw frequency-coordinate
condition numbers. Exact calibrations at arbitrarily close
but distinct gaps are assumed. The theorem furnishes no uniform
radius as windows, their separation, priors, \(K\) or \(\Omega\)
vary. Neither the witness nor the proof of the converse is a
statistical-noise theorem. Adaptive menus, pooling across
scales, unbounded frequency schedules, optimized raw gaps,
finite-shot statistics, additional observables and additional
switch constraints are not covered.

\section{Executable diagnostics}
\label{sec:diagnostics}

The source archive contains the original single-gap checker, the unchanged multi-gap script from the proof record and the independent audit's multiprecision check, plus the exact series check. These illustrate the analytic proof but are not premises for it. All scripts require no stochastic inputs or external data; the archived output records the tested environment.

The single-gap checker verifies exactly the sine/cosine principal parts, kernel series and a three-node Vandermonde moment correction with target second moment $1/8$. Its smooth-profile example uses three windows centred at $(0,2.4,4.8)$, half-width one, gap $3$, degree-two moment constraints, floor mass $0.15$ and peak radius $0.18$. Weighted polynomial elimination produces a local feature basis. The full derivative includes both endpoints, has a structural lower-left zero block and is row-scaled for reporting. At Gauss--Legendre orders 256 and 512 the full minimum singular values are approximately $0.013491921$ and $0.013491932$; maximum discrete moment residuals are $1.49\times10^{-14}$ and $3.3\times10^{-14}$. These are discrete, preconditioned values.

The simultaneous-menu checker uses centres $(2,4.4,6.8)$, half-width one, separation $0.4$, gaps $(0,5,11,19,29)$, hence $L=9$ and $N=27$. Its smooth normalized mixture has a floor of mass $0.12$ and two equal peaks of mass $0.44$, local centres $\pm0.30$, radius $0.10$. Degree-two moments are those of this fixed continuum mixture. Projection against $1,x,x^2$ (local coordinate $x$) removes the same polynomial space as absolute-time moments. In this example local block sizes are $18$ and $9$. The physical nonzero factor $A$ is divided out only for diagnostics. Numerical outputs are summarized in Table~\ref{tab:diagnostics}.

\begin{table}[htbp]
\centering
\small
\caption{Shared-switch multi-gap diagnostic. Singular values refer to normalized local residual and row-scaled full matrices; moment residuals are discrete.}
\label{tab:diagnostics}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Order & Local $18$ & Local $9$ & Full $27$ & Moment residual\\
\midrule
256 & $1.296110\,10^{-5}$ & $0.05209981$ & $3.630293\,10^{-6}$ & $1.19\,10^{-10}$\\
512 & $1.296115\,10^{-5}$ & $0.05209985$ & $3.628995\,10^{-6}$ & $2.30\,10^{-10}$\\
\bottomrule
\end{tabular}
\end{table}

The lower-left block is exactly zero in the assembled matrix. The change of full smallest singular value between orders is $1.2986\times10^{-9}$. The quadrature estimates of the continuum second moment differ slightly ($0.0995652320$ and $0.0995649245$), not a change of the prescribed physical moments. Small singular values reveal potentially poor conditioning. No certified integration error, exact numerical moment certificate or finite-$H$ nonlinear solver is claimed.

A distinct audit diagnostic evaluates atomic features together with $1,t,t^2$ at $t_k=1+k/18$, $1\le k\le17$ in $[1,2]$. Partner intervals $[3,4]$ and $[5,6]$ have nodes $(13/4,15/4)$ and $(21/4,23/4)$, weights $(2/5,3/5)$ and $(1/4,3/4)$, respectively. With zero and positive gaps $\sqrt2,7,5\pi$, the column-normalized $17\times17$ evaluation matrix has a multiprecision determinant $-1.223032843849960798\times10^{-68}$ at both 70 and 100 decimal digits to the reported precision. This directly probes the mixed zero, real/imaginary, polynomial and multi-atom case by a different numerical method. It is strongly ill-conditioned and is not a rigorous determinant lower bound. Independently checked exact series include the coefficient $-191/945$ of $x^6$ in $(x/\sinh x)^6$. Universal rank, positivity and the nonlinear alias follow only by the analytic argument.

The known-scale threshold comes with two additional, unchanged symbolic scripts. The original \texttt{check\_t143\_b\_r01.py} verifies the folded sixth stencil moments and exact Fourier factor, the sinc and curvature-ratio series, the zero jets through degree five (and the constant fourth even jet after division by $d^6$), 19 exact confluent Newton matrices, the nonzero-phase jet leading coefficients, and a two-partner rational zero-cluster rank of $15/15$ including degree-two moment polynomials. The independent \texttt{check\_t143\_b\_r02.py} uses local square-root Taylor multipliers and exact real phase-block ranks, testing 29 typed compactification patterns with two partners and polynomial nuisance through degree seven. It also verifies 96 exact divided differences including spacing $10^{-120}$, as well as the Chebyshev factor and an independent signed leading-gap check. Both scripts pass with SymPy 1.14.0. These finite algebraic diagnostics do not certify the smooth physical nonlinear inversion numerically or yield a bound on raw-coordinate condition numbers; the uniform result follows from the analytic proof in Sec.~\ref{sec:known-scale-threshold}.

\section{Interpretation, prior comparison and scope}

Theorem~\ref{thm:main} says that the two finite observation images intersect: with only the stipulated exact records and shared moment calibrations supplied, a curvature classifier cannot correctly distinguish every admissible curved and flat world. It is not a proof of equality of the pointwise correlators for the fixed physical clocks, nor a flat representation of every curved record. In particular, it does not invalidate the conformal-coordinate chirp calculation: it invalidates the stronger inference from failure of a pointwise transport to finite-record injectivity under this switch nuisance. The alias is of order $H^2$ in the switches and exact in the observations.

Theorem~\ref{thm:known-scale-threshold} addresses a different quantifier order. If $H>0$ of the curved hypothesis is known, a predetermined choice of four nonnegative settings in a fixed bounded gap interval, depending on $H$, distinguishes every admissible curved and flat record for sufficiently small $H$. For any bounded menu of at most three settings the observation images still intersect at every sufficiently small $H$, with a curvature radius uniform over the menu and exact $O(H^2)$ switch perturbations. The fixed-menu theorem is not contradicted: its menu-dependent radius need not include the scale used to select that particular four-setting design. The new result neither measures derivative records at repeated gaps nor establishes noise-optimal discrimination.

The physical inputs are established forward correlator results \cite{LoukoToussaint2016,AhmedFarukRahman2023}; the new inverse problem addressed here is the simultaneous finite-data map under positive smooth moment-fibre constraints. A different detector comparison \cite{FooEtAl2021} uses a quantum-controlled superposition of trajectories to access nonlocal information for a massless scalar field, comparing finite-temperature Minkowski and expanding de Sitter. That richer observation and different comparator do not prove or contradict the present theorem. The literature comparison is targeted rather than an exhaustive determination of priority. The main contributions are exact fixed-menu non-identifiability and the sharp bounded known-scale design threshold, not a novel density two-point formula. The centered difference stencil and confluent divided differences themselves are classical \cite{Fornberg1988,deBoor2005}; their use here is to exploit the inverse-sixth physical kernel and to establish the uniform shared-switch alias at at most three settings.

The following restrictions are essential for interpreting the result.
\begin{itemize}
 \item For the fixed-menu theorem, frequencies, windows and moments are fixed first; the profiles and radius are then chosen. For the known-scale theorem the windows, priors, $K$ and a finite positive gap bound $\Omega$ are fixed; the same predetermined menu in both worlds may depend arbitrarily on the known $H$ of the curved hypothesis. The uniform radius for at most three settings includes arbitrarily near-coincident positive gaps and gaps tending to zero, not actual derivative measurements. It is not uniform for growing menu size, unbounded gaps, varying priors, varying windows or vanishing separation. There is no assertion of one universal nominal tuple or equality of the entire observation images. The analytic-continuation argument is in complexified partner time, not an extrapolation of finite frequency equality to a continuum.
 \item The four-setting witness gives a raw contrast separation bounded below by a positive constant times $H^8$ at the specified design. This is not an optimized signal-to-noise rate, a finite-precision guarantee or an assertion about measurement uncertainty. The exact changes of coordinates in the converse may be ill-conditioned in raw data.
 \item An adaptive or history-dependent selection of measurement frequencies is not included. Nor is any infinite or continuum menu, or pooling observations over multiple curvature scales. Only deterministic exact off-diagonal integrals are matched, not diagonal terms, higher or repeated records, full detector states or outcome distributions. In particular no finite-shot, statistical-noise or sample-complexity assertion follows.
 \item Window switches vary independently within their respective moment fibres. A common shape across the menu is enforced; a common cross-window shape, translated copies of a single unknown switch, fixed parametric family or fully known calibrated complete shapes are outside the theorem. No assertion is made about arbitrary hard saturated bounds.
 \item Only one comoving geodesic, the massless Dirac conformal vacuum and the inertial Minkowski vacuum comparator are covered. Other states, massive fields, spatially distinct trajectories, different metrics and renormalization prescriptions need separate analysis.
\end{itemize}

\section{Conclusion}
For the specified model, no fixed finite prechosen calibrated frequency menu restores universal curvature discrimination at all sufficiently small curvature scales under only finitely many smooth-feasible polynomial moment constraints on a shared per-window real switch. Exponential-rational separation, exact positive moment smoothing and the full shared-shape triangular inverse yield a nonlinear flat alias, with a menu-dependent curvature radius. When the positive curvature scale is known and a bounded predetermined design may depend on it, the exact minimum is instead four nonnegative settings. The sixth centered difference cancels the inverse-sixth separated kernel and gives a raw range gap bounded below by a positive constant times $H^8$. For at most three settings, even and normalized odd squared-gap divided differences, joint Hermite-jet rank and a compact finite cover of local inversions prove a uniform exact alias even for arbitrarily rapid coalescence. The two theorems jointly describe the distinction between fixed-menu non-identifiability and known-scale bounded design, within the stated deterministic observation map and not beyond it.

\paragraph{Reproducibility.}
The accompanying archive contains this TeX source, the bibliography, canonical PDF, the actual R01 diagnostic, verbatim embedded R03 and R04 diagnostic scripts, the audit's exact series check, recorded diagnostic outputs, provenance checksum identities, and a SHA-256 manifest. The Rev2 additions comprise the new section source, the two new bibliography entries, the byte-identical original and independent known-scale symbolic checks, their recorded output, and the R01/R02 provenance checksum identities. No numerical rank test is used as proof.

\section*{AI assistance}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}